\documentclass[11pt]{article}

\usepackage[a4paper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{tikz}
\usepackage{tikzpagenodes}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{pdftitle={Continuous Euclidean Transport},pdfauthor={F. D. W. H. K.},pdflang={en}}

\newcounter{changemark}
\newcommand{\MarginInsertionGlyph}{%
  \begin{tikzpicture}[x=.78ex,y=.78ex,baseline=-.45ex]
    \node[font=\scriptsize\sffamily,inner sep=0pt,outer sep=0pt,text=black!35]
      at (0,1.08) {a};
    \draw[draw=black!35,line width=.52pt,line cap=round,line join=round]
      (-.72,.28)--(0,-.50)--(.72,.28);
  \end{tikzpicture}%
}
\newcommand{\ChangeStart}{%
  \stepcounter{changemark}%
  \tikz[remember picture,overlay]\coordinate (changestart-\arabic{changemark});%
  \begin{tikzpicture}[remember picture,overlay]
    \node[anchor=center,inner sep=0pt,font=\normalsize\ttfamily,text=black!35] at
      ([xshift=12mm]current page.west |- changestart-\arabic{changemark}) {\_};
  \end{tikzpicture}%
}
\newcommand{\ChangeEnd}{%
  \tikz[remember picture,overlay]\coordinate (changeend-\arabic{changemark});%
  \begin{tikzpicture}[remember picture,overlay]
    \node[anchor=center,inner sep=0pt,font=\normalsize\ttfamily,text=black!35] at
      ([xshift=-12mm]current page.east |- changeend-\arabic{changemark}) {\_};
  \end{tikzpicture}%
}

\title{Continuous Euclidean Transport}
\author{F. D. W. H. K.\enspace\enspace\textit{in}\enspace\enspace D\kern0.141em I\kern0.141em A\kern0.141em L\kern0.141em O\kern0.141em G\kern0.141em U\kern0.141em E}
\date{30 April 2026}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}
\newtheorem{corollary}{Corollary}

\theoremstyle{remark}
\newtheorem*{remark}{Remark}

\newcommand{\ComplementStartMark}{%
  \tikz[remember picture,overlay,baseline]{%
    \coordinate (compstart) at (0,0);%
    \node[anchor=east,inner sep=0pt,text=black,font=\normalsize\bfseries]
      at ([xshift=-4mm]current page text area.west |- compstart) {\_};%
  }%
}
\newcommand{\ComplementEndMark}{%
  \tikz[remember picture,overlay,baseline]{%
    \coordinate (compend) at (0,0);%
    \node[anchor=west,inner sep=0pt,text=black,font=\normalsize\bfseries]
      at ([xshift=4mm]current page text area.east |- compend) {\_};%
  }%
}

\begin{document}

\maketitle
\begin{tikzpicture}[remember picture,overlay]
\node[
  anchor=north west,
  align=left,
  font=\footnotesize\sffamily,
  text=black!80
] at ([xshift=10mm,yshift=-8mm]current page.north west) {
  \textit{D\'epos\'e le} 30 avril 2026. DOI de version : 10.5281/zenodo.19899680.\\
  \textit{Version canonique :} 14 septembre 2026. DOI de r\'ef\'erence : 10.5281/zenodo.22757877.\\
  1 novembre 2026. \textit{\'Etat : version canonique pr\'ecis\'ee.}
};
\end{tikzpicture}

\begin{tikzpicture}[remember picture,overlay]
  \node[anchor=center,inner sep=0pt] at
    ([xshift=4.5mm,yshift=-19.9mm]current page.north west) {\MarginInsertionGlyph};
\end{tikzpicture}

\begin{abstract}
We record Euclidean transport under continuous variation of a positive real
base. An exact base-change formula is given for the remainder together with
the induced quotient correction, and the discrete transport invariant is
recovered under the unit base change \(n\mapsto n+1\).
\end{abstract}

Let \(x\ge0\) and \(y>0\). Write
\[
x=Q_y(x)y+R_y(x),\qquad
Q_y(x)=\left\lfloor\frac{x}{y}\right\rfloor,
\qquad
R_y(x)=x-y\left\lfloor\frac{x}{y}\right\rfloor,
\qquad
0\le R_y(x)<y.
\]

Change the base from \(y\) to \(Y=y+\Delta y>0\), where
\(\Delta y\in\mathbb R\), and put \(q=Q_y(x)\), \(r=R_y(x)\). Then
\[
x=qy+r=qY+(r-q\Delta y).
\]
To reduce the final term to \([0,Y)\), define
\[
\ell=\left\lfloor\frac{r-q\Delta y}{Y}\right\rfloor.
\]
The new Euclidean coordinates are therefore
\[
Q_Y(x)=q+\ell,
\qquad
R_Y(x)=r-q\Delta y-\ell Y.
\]
Hence \(R_Y(x)\) is the unique representative in \([0,Y)\) of
\(r-q\Delta y\) modulo \(Y\). With
\[
u\equiv v\pmod Y
\quad\Longleftrightarrow\quad
u-v\in Y\mathbb Z,
\]
the transport law is
\[
R_{y+\Delta y}(x)
\equiv
R_y(x)-Q_y(x)\Delta y
\pmod{y+\Delta y}.
\]
Equivalently, if \(q=Q_y(x)\), \(r=R_y(x)\), and
\(R=R_{y+\Delta y}(x)\), then
\[
R\equiv r-q\Delta y\pmod{y+\Delta y}.
\]

For the unit change \(y=n\), \(\Delta y=1\), this becomes
\[
R\equiv r-q\pmod{n+1},
\]
which is the discrete Euclidean transport invariant.

On every open interval on which \(Q_y(x)\) is constant,
\[
R_y(x)=x-Q_y(x)y,
\qquad
\frac{d}{dy}R_y(x)=-Q_y(x).
\]
Equivalently, away from quotient thresholds,
\[
dR_y(x)=-Q_y(x)\,dy.
\]

\ChangeStart{}For \(x>0\) and every integer \(m\ge1\), more precisely,
\[
Q_y(x)=m
\quad\Longleftrightarrow\quad
\frac{x}{m+1}<y\le\frac{x}{m},
\]
so on this half-open plateau
\[
R_y(x)=x-my.
\]
\ChangeEnd{}Thus the remainder moves locally linearly with velocity \(-Q_y(x)\).

For \(x>0\), quotient changes occur exactly at the thresholds
\[
t=\frac{x}{m},
\qquad
m\in\mathbb{Z}_{>0}.
\]
At such a threshold,
\[
R_t(x)=0,
\qquad
\lim_{h\downarrow0}R_{t-h}(x)=0,
\qquad
\lim_{h\downarrow0}R_{t+h}(x)=t.
\]
\ChangeStart{}Thus \(y\mapsto R_y(x)\) is left-continuous at every threshold, with a
rightward jump of magnitude \(t=x/m\).\ChangeEnd{}
Consequently, \(y\mapsto R_y(x)\) is piecewise affine and discontinuous at
these thresholds. Here \textit{continuous} refers to variation through positive real base parameters,
not to global continuity of the remainder function.

\clearpage
\setcounter{page}{1}

\begin{tikzpicture}[remember picture,overlay]
\node[
  anchor=north west,
  align=left,
  font=\footnotesize\sffamily,
  text=black!80
] at ([xshift=10mm,yshift=-8mm]current page.north west) {
  \textit{Source :} 14 septembre 2026. DOI de r\'ef\'erence : \href{https://doi.org/10.5281/zenodo.22757877}{10.5281/zenodo.22757877}.\\
  1 novembre 2026. \textit{Compl\'ement au canon.}
};
\end{tikzpicture}

\begin{theorem}[Global transport with threshold jumps]
\ComplementStartMark{}Let \(x>0\) and \(0<a<b\). Then
\[
R_b(x)-R_a(x)
=
-\int_a^b Q_y(x)\,dy
+
\sum_{\substack{m\ge1\\ a\le x/m<b}}\frac{x}{m}.
\]
The threshold interval is exactly \([a,b)\): a jump at \(a\) is included,
whereas a jump at \(b\) is excluded.
\end{theorem}

\begin{proof}
There are only finitely many thresholds \(x/m\) in \([a,b]\). Between
successive thresholds the remainder is affine with derivative \(-Q_y(x)\).
At the threshold \(t=x/m\), the left-continuous remainder has rightward jump
of size \(t\). Summing the affine changes and the jumps over the finite
partition gives the formula. The half-open convention follows from the value
of the remainder at a threshold: the jump occurs immediately to its right.
\end{proof}

\begin{corollary}[Stieltjes transport law]
For \(x>0\), as an equality of signed Radon measures on \((0,\infty)\),
\[
dR_y(x)
=
-Q_y(x)\,dy
+
\sum_{m\ge1}\frac{x}{m}\,\delta_{x/m}.
\]
The atomic sum is locally finite on \((0,\infty)\).
\end{corollary}

\begin{proof}
On every compact subinterval of \((0,\infty)\), only finitely many thresholds
occur. The absolutely continuous part is the local derivative \(-Q_y(x)\),
and each threshold \(x/m\) contributes an atom equal to its jump size
\(x/m\).
\end{proof}

\begin{proposition}[Atomic derivative of the quotient]
For \(x>0\), locally on \((0,\infty)\),
\[
dQ_y(x)=-\sum_{m\ge1}\delta_{x/m}.
\]
Consequently,
\[
dR=-Q\,dy-y\,dQ,
\]
which recovers the Stieltjes transport law.
\end{proposition}

\begin{proof}
At each threshold \(x/m\), the quotient drops from \(m\) to \(m-1\), so its
jump is \(-1\); away from thresholds it is constant. Since
\(R_y(x)=x-yQ_y(x)\), the bounded-variation product rule gives
\(dR=-Q\,dy-y\,dQ\). At the atom \(y=x/m\), the measure \(-y\,dQ\) has mass
\(x/m\).
\end{proof}

\begin{theorem}[Exact harmonic integral]
Let \(x>0\), \(0<a<b\), and put
\[
q_a=\left\lfloor\frac{x}{a}\right\rfloor,
\qquad
q_b=\left\lfloor\frac{x}{b}\right\rfloor,
\qquad
H_j=\sum_{m=1}^{j}\frac1m,
\quad H_0=0.
\]
Then
\[
\int_a^b\left\lfloor\frac{x}{y}\right\rfloor dy
=
R_a(x)-R_b(x)+x\bigl(H_{q_a}-H_{q_b}\bigr).
\]
\end{theorem}

\begin{proof}
The thresholds in \([a,b)\) are exactly \(x/m\) with
\(q_b<m\le q_a\). Their total jump contribution is therefore
\[
\sum_{m=q_b+1}^{q_a}\frac{x}{m}
=x\bigl(H_{q_a}-H_{q_b}\bigr).
\]
Rearranging the global transport identity gives the formula.
\end{proof}

\begin{theorem}[Exact total variation]
For \(x>0\) and \(0<a<b\),
\[
\operatorname{Var}_{[a,b]}(R_\bullet(x))
=
\int_a^b Q_y(x)\,dy
+
\sum_{\substack{m\ge1\\a\le x/m<b}}\frac{x}{m}.
\]
Equivalently,
\[
\operatorname{Var}_{[a,b]}(R_\bullet(x))
=
R_a(x)-R_b(x)+2x\bigl(H_{q_a}-H_{q_b}\bigr).
\]
\end{theorem}

\begin{proof}
Between thresholds the remainder decreases with slope \(-Q_y(x)\le0\), so
the variation of its affine pieces is \(\int_a^b Q_y(x)\,dy\). Each threshold
contributes its positive jump size \(x/m\). The second identity follows from
the harmonic integral theorem.
\end{proof}

\begin{corollary}[Vanishing remainder and infinite variation]
For every fixed \(x>0\),
\[
\lim_{y\downarrow0}R_y(x)=0,
\qquad
\operatorname{Var}_{(0,b]}(R_\bullet(x))=+\infty
\quad(b>0).
\]
Moreover, for fixed \(x,b>0\),
\[
\operatorname{Var}_{[a,b]}(R_\bullet(x))
=
2x\log\frac{b}{a}+O_{x,b}(1)
\qquad(a\downarrow0).
\]
\end{corollary}

\begin{proof}
The defining bound \(0\le R_y(x)<y\) gives the limit. The variation dominates
the sum of the jump sizes \(x/m\) over all sufficiently large \(m\), which is
a tail of the divergent harmonic series. For the asymptotic, use
\[
Q_y(x)=\frac{x}{y}-\left\{\frac{x}{y}\right\},
\qquad 0\le\left\{\frac{x}{y}\right\}<1,
\]
together with \(H_N=\log N+\gamma+O(1/N)\) in the exact variation formula.
\end{proof}

\begin{theorem}[Scaling and the normalized trajectory]
For \(x>0\), set \(u=y/x\). Then
\[
Q_y(x)=\left\lfloor\frac1u\right\rfloor,
\qquad
\frac{R_y(x)}{x}
=
1-u\left\lfloor\frac1u\right\rfloor.
\]
Equivalently, for every \(c>0\),
\[
Q_{cy}(cx)=Q_y(x),
\qquad
R_{cy}(cx)=cR_y(x).
\]
Thus, after scaling both axes by \(x\), all positive represented numbers have
the same remainder trajectory.
\end{theorem}

\begin{proof}
Since \(u=y/x\), one has \(x/y=1/u\). Substitution in the definitions gives
the first two identities. Replacing \((x,y)\) by \((cx,cy)\) leaves their
ratio unchanged and scales the remainder by \(c\).
\end{proof}

\begin{proposition}[Fractional part and full normalized oscillation]
For every \(x\ge0\) and \(y>0\),
\[
R_y(x)=y\left\{\frac{x}{y}\right\}.
\]
For fixed \(x>0\), put \(\rho_y(x)=R_y(x)/y\). Then
\[
\operatorname{Clust}_{y\downarrow0}\rho_y(x)=[0,1].
\]
\end{proposition}

\begin{proof}
The fractional-part identity is immediate from
\(R_y=x-y\lfloor x/y\rfloor\). Hence \(\rho_y(x)=\{x/y\}\in[0,1)\). For any
\(\alpha\in[0,1)\), choose \(y_m=x/(m+\alpha)\); then \(y_m\downarrow0\) and
\(\rho_{y_m}(x)=\alpha\). To obtain the endpoint \(1\), let
\(\alpha_m\uparrow1\) and take \(y_m=x/(m+\alpha_m)\). Thus every point of
\([0,1]\) is a limit point, and no other limit point is possible.
\end{proof}

\begin{theorem}[Composition across positive real bases]
For \(y>0\), let
\[
\mathcal E_y=\mathbb Z_{\ge0}\times[0,y),
\qquad
e_y(q,r)=qy+r.
\]
For positive real bases \(a,b\), define
\[
\Phi_{a\to b}=e_b^{-1}\circ e_a.
\]
Then for all \(a,b,c>0\),
\[
\Phi_{a\to b}^{-1}=\Phi_{b\to a},
\qquad
\Phi_{b\to c}\circ\Phi_{a\to b}=\Phi_{a\to c}.
\]
Thus Euclidean re-expression is exactly reversible and independent of the
chosen sequence of intermediate positive bases.
\end{theorem}

\begin{proof}
For every positive base \(y\), Euclidean division makes \(e_y\) a bijection
from \(\mathcal E_y\) to \([0,\infty)\). Hence
\(\Phi_{a\to b}=e_b^{-1}\circ e_a\). Inversion gives
\(\Phi_{a\to b}^{-1}=e_a^{-1}\circ e_b=\Phi_{b\to a}\), and composition gives
\[
\Phi_{b\to c}\circ\Phi_{a\to b}
=e_c^{-1}\circ e_b\circ e_b^{-1}\circ e_a
=e_c^{-1}\circ e_a
=\Phi_{a\to c}.
\]
\end{proof}

\begin{remark}
The unnormalized remainder tends to zero as the base tends to zero, while
its total variation diverges and its normalized remainder has the full
cluster set \([0,1]\). These are simultaneous exact statements about the same
deterministic trajectory; no probabilistic interpretation is required.\ComplementEndMark{}
\end{remark}


\clearpage
\section*{Bibliographical note}
\noindent\textit{20 December 2026.}

The canonical paper and its \emph{Compl\'ement au canon} retain their
respective texts and statement numbering. The following connections
are recorded separately.

The real-base law extends the discrete transport developed in the
decomposition and transport notes \cite{opening,update,transport}, and
continues the number-first trajectory of \cite{motion}. On compact
subintervals of the positive base axis, \(Q\) and \(R\) are functions of
bounded variation. The measure formula in the complement is an explicit
instance of the bounded-variation derivative and product rule
\cite{afp}. The left-continuous representative accounts for its
\([a,b)\) convention; the distributional derivative is independent of
the chosen values at the thresholds.

\subsection*{Harmonic mass and variation}

For \(a=x/N\), \(N\ge1\), and \(b>x\), the total jump mass is exactly
\[
 xH_N=x\frac{\operatorname{A001008}(N)}{\operatorname{A002805}(N)}
\]
\cite{a001008,a002805}.
In fact, using the complement's exact variation identity and the
classical limit \(H_N-\log N\to\gamma\) \cite{dlmf}, for fixed \(x,b>0\)
one obtains
\[
 \lim_{a\downarrow0}\left(
 \operatorname{Var}_{[a,b]}(R_\bullet(x))-2x\log\frac{b}{a}
 \right)
 =2x\left(\gamma+\log\frac{x}{b}-H_{q_b}\right)-R_b(x).
\]
Here \(q_b=\lfloor x/b\rfloor\); this follows from
\(R_a\to0\) and \(\log q_a-\log(x/a)\to0\).
At \(b=x\) the finite part is \(2x(\gamma-1)\).
Likewise, writing \(\rho_y(x)=R_y(x)/y=x/y-Q_y(x)\), the harmonic
integral with \(b=x\) gives
\[
 \int_0^x\rho_y(x)\,dy=x(1-\gamma),
\]
by taking \(a\downarrow0\) in
\(x\log(x/a)-R_a(x)-x(H_{q_a}-1)\).

\subsection*{The fractional-part kernel}

The normalized remainder \(\rho_y(x)=\{x/y\}\) is also the classical
reciprocal fractional-part kernel of the Riemann zeta function.
For \(x>0\) and \(0<\operatorname{Re}s<1\),
\[
 \int_0^\infty\rho_y(x)y^{s-1}\,dy
 =x^s\int_0^\infty\frac{\{t\}}{t^{s+1}}\,dt
 =-x^s\frac{\zeta(s)}{s}.
\]
The substitution is \(t=x/y\); the integral converges absolutely since
\(\rho_y\) is bounded near zero and equals \(x/y\) for \(y>x\).
The last equality is the classical fractional-part representation
\cite[Equation (2.1.5)]{titchmarsh}; equivalently it follows by splitting
the integral at \(1\) and using \cite[Equation 25.2.8]{dlmf} with \(N=1\).
This records an existing analytic representation in the terminology of
the trajectory; no new assertion about the zeta function is made.


\begin{thebibliography}{9}

\bibitem{HK1}
Fr\'ed\'eric D.\,W. Heidenthal-K\"onig
\textit{in} \textsc{Dialogue},
\emph{Euclidean Decomposition \\of the Multiplication Table}, 2026.

\bibitem{HK4}
Fr\'ed\'eric D.\,W. Heidenthal-K\"onig
\textit{in} \textsc{Dialogue},
\emph{Euclidean Transport Update \\for the Multiplication Table}, 2026.

\bibitem{HK5}
Fr\'ed\'eric D.\,W. Heidenthal-K\"onig
\textit{in} \textsc{Dialogue},
\emph{Euclidean Transport of Multiplication}, 2026.

\bibitem{HK6}
Fr\'ed\'eric D.\,W. Heidenthal-K\"onig
\textit{in} \textsc{Dialogue},
\emph{On the Motion of Numbers}, 2026.

\end{thebibliography}

\clearpage
\begin{thebibliography}{B99}
\bibitem[B1]{opening}
Fr\'ed\'eric D.\,W. Heidenthal-K\"onig, \emph{Euclidean Decomposition of the Multiplication Table}, 2026. \href{https://doi.org/10.5281/zenodo.18960358}{doi:10.5281/zenodo.18960358}. Hexagon: \href{https://hexagonmath.org/2612.03036v2}{2612.03036v2}.

\bibitem[B2]{update}
Fr\'ed\'eric D.\,W. Heidenthal-K\"onig, \emph{Euclidean Transport Update for the Multiplication Table}, 2026. \href{https://doi.org/10.5281/zenodo.19121230}{doi:10.5281/zenodo.19121230}. Hexagon: \href{https://hexagonmath.org/2612.04041v1}{2612.04041v1}.

\bibitem[B3]{transport}
Fr\'ed\'eric D.\,W. Heidenthal-K\"onig, \emph{Euclidean Transport of Multiplication}, 2026. \href{https://doi.org/10.5281/zenodo.19273836}{doi:10.5281/zenodo.19273836}. Hexagon: \href{https://hexagonmath.org/2612.04630v1}{2612.04630v1}.

\bibitem[B4]{motion}
Fr\'ed\'eric D.\,W. Heidenthal-K\"onig, \emph{On the Motion of Numbers}, 2026. \href{https://doi.org/10.5281/zenodo.19390886}{doi:10.5281/zenodo.19390886}. Hexagon: \href{https://hexagonmath.org/2612.04657v1}{2612.04657v1}.

\bibitem[B5]{afp}
L.~Ambrosio, N.~Fusco and D.~Pallara, \emph{Functions of Bounded Variation and Free Discontinuity Problems}, Oxford University Press, 2000.

\bibitem[B6]{a001008}
OEIS Foundation Inc., A001008 (numerators of harmonic numbers). \url{https://oeis.org/A001008}.

\bibitem[B7]{a002805}
OEIS Foundation Inc., A002805 (denominators of harmonic numbers). \url{https://oeis.org/A002805}.

\bibitem[B8]{dlmf}
NIST Digital Library of Mathematical Functions, Sections 5.2(ii), Euler's constant, and 25.2(iii), representations by the Euler--Maclaurin formula. \url{https://dlmf.nist.gov/5.2.E3}; \url{https://dlmf.nist.gov/25.2.E8}.

\bibitem[B9]{titchmarsh}
E.~C. Titchmarsh, \emph{The Theory of the Riemann Zeta-Function}, 2nd ed., revised by D.~R. Heath-Brown, Clarendon Press, Oxford, 1986, \S2.1.

\end{thebibliography}
\end{document}